\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,longtable,array}
\usepackage{tikz}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Exact compression of shortest Boolean corridors},pdfauthor={Robert Barritz},pdfsubject={Provisional preprint, Version 1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{assumption}{Assumption}
\newcommand{\suppfile}{\nolinkurl{Exact_compression_of_shortest_Boolean_corridors_V1_support.zip}}
\newcommand{\reportpath}{\nolinkurl{support/audits/VERIFICATION_AND_REPRODUCIBILITY.md}}
\newcommand{\bit}{\{0,1\}}
\newcommand{\evenodd}{\mathcal E}
\newcommand{\odd}{\mathcal O}

\PaperTitle{Exact compression of shortest Boolean corridors}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{20 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
A binary pair-cost network assigns a cost to each boundary configuration
by minimizing over its hidden variables. We study four boundary bits
whose eight costs of one parity lie strictly below the eight of the other.
For a normalized shortest corridor, a chain of three triangles joins two
hidden end triangles. Under Assumption~\ref{ass:claw} (synchronized preferred minimizers) and the E51 finite-sector premise,
every such corridor has an exact realization with at most nineteen
genuine pair interactions, treewidth at most two, nonnegative rational
cells, and the original separate constant. The proof uses a floor and
contact criterion for replacing a private arm. When the two fixed-outside
replacements fail, a joint comparison selects a feasible decrease in two costs of the
opposite end's bare arm. The decrease creates a new minimizing
assignment and permits the first arm removal. We also give a strict four-triangle source
whose response is infeasible on four specified nineteen-scope layouts,
at the original separate constant, even with every target table free and with arbitrary nonnegative real cells.
\end{abstract}
\PaperAssuranceStatus{Both principal results are provisional. The compression
proof states assumptions about selected minimizing assignments and relies
on inherited exact solver exclusions. The four-layout obstruction uses
checked rational and propositional certificates. Fresh AI sessions reviewed
the first Version 1 files after eight private drafts. One reconstructed
the four obstruction formulas and checked their certificates. Another,
from the model that supplied those proofs, audited the exposition.
The synchronization premise and the solver exclusions still need
independent assurance. No human mathematical examination is recorded.}

\section{Introduction}

The boundary response of a network records what the observed bits can
achieve when the hidden bits are chosen optimally. Exact compression
asks for a smaller network with the same response. We count interacting
pairs, require nonnegative cells and treewidth at most two, and fix the
separate constant. These constraints arise together in the earlier
ternary compression and Sun-tree realization results
\cite{ternary,parity,suntrees}. Exact preservation of terminal cut values
is a related objective in mimicking networks \cite{mimicking}. Here pair
tables can be arbitrary nonnegative costs, so the problem includes
interactions other than cut penalties. Pseudo-Boolean quadratization
shares the pointwise minimum over auxiliary bits, with auxiliary count
a common resource measure \cite{quadratization}.

The main result closes the strict, normalized shortest-corridor case
conditional on its stated premises. Its central step is to remove one
of two obstructing private arms. The fixed-outside test fails when
necessary contacts force the deficient parity bank of a three-bit
profile to remain too low. We select a cost withdrawal by comparing
the two ends on the \emph{same} source. An affordable withdrawal creates
a new contact and the repaired arm can then be packed by cube flow.
The intermediate network has one private arm and is handled using its
own minimizing assignments. Section~\ref{sec:obstruction} shows a
limit of using the same four target layouts on a longer corridor.

\Needspace{6\baselineskip}
\section{Model and the shortest corridor}

Write \(i=(a,b,c,d)\in\bit^4\) for a boundary assignment and \(h\)
for the hidden assignment. A scope is an unordered pair of vertices
carrying a four-cell table. Its interaction is genuine if
\(J(T)=T_{00}+T_{11}-T_{01}-T_{10}\ne0\). We allow listed zero and
additive tables. The response and its primitive part are
\[
 F_i=C+f_i,\qquad
 f_i=\min_h\sum_{\{j,k\}\in E}T_{jk}((i,h)_j,(i,h)_k).
\]
The separate constant \(C\) is any finite rational and may be negative. We use \(f\) in the proof
and preserve the absolute values \(F\) by retaining \(C\).
A strict parity gap means that all eight rows of one Hamming parity
have smaller costs than all eight of the other. Call the lower rows
\emph{preferred}, and write \(\gamma>0\) for the least unpreferred cost
minus the greatest preferred cost. Row numbers \(0,\dots,15\) order the
binary words \(abcd\) lexicographically. The same convention numbers
local three-bit assignments \(0,\dots,7\).

\paragraph{Definition (normalized shortest corridor).}
The structural input is a corridor with disjoint end triples \(uvw,pqt\)
and middle interfaces \(uw,pt\). The \emph{roots} are the two vertices of
each interface. The arms at \(a,b,c,d\) meet the pole pairs \(uv,vw,pq,qt\),
respectively. Each of the two vertices through which an arm attaches is
a pole. The shared poles \(v,q\) are inner and the four roots are outer.
A bare \(a\)-arm consists of the two direct scopes \(au,av\), called its
spokes. A private \(a\)-arm has its own bit \(r\) joined to \(a,u,v\),
and at most one extra direct scope from \(a\) to a pole. This extra scope
is a bypass, outer at \(u\) or inner at \(v\). Use the same convention
at the other arms. Each private bit belongs to its own arm and is
distinct from all other variables. A bag decomposition for every arm
meets the rest at its pole pair. In the arm replacement test, the arm
owns the table on that pole pair. Other end tables belong to the outside.

There are three middle triangle bags. Consecutive bags meet on a pair,
and each vertex occurs in a consecutive interval of bags. In this class,
the allowed middle scopes beyond the two end triangles are the four
spokes \(ux,wx,px,tx\) at a single extra bit \(x\), and one cross from
\(\{up,ut,wp,wt\}\). The active pair is the pair of vertices shared
with the next part of the path. For example, the three bags for \(wp\)
are \(uwx,wxp,xpt\), with active pairs \(uw,wx,xp,pt\). All pairs are
listed at most once. Cells are finite nonnegative rationals, with zero
or additive tables allowed.

This structural normal form is the domain of the theorem. A reduction
from a general source to this form would require separate hypotheses.
Within the domain we also use \emph{gauges}, which here are variable
renamings and bit complements, with the same permutations on the table
indices. They carry complete assignments bijectively, preserve \(C\),
nonnegative rational cells and treewidth, and preserve the genuine
pair count because a mixed difference changes by at most a sign.
Undoing the boundary permutation returns all sixteen values in their
original order. Swapping \(a\) with \(b\) and \(u\) with \(w\) together, or swapping
\(c\) with \(d\) and \(p\) with \(t\) together, relabels the cross
and carries the arms along with it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.84cm,y=.8cm,every node/.style={circle,draw,inner sep=1.9pt,minimum size=16pt,fill=white},end/.style={black!65},spoke/.style={blue!55!black,line width=.8pt}]
  \node (a) at (-4,1.45) {$a$}; \node (b) at (-4,-.75) {$b$};
  \node (u) at (-2,1.45) {$u$}; \node (w) at (-2,-.75) {$w$};
  \node (v) at (-3,0.35) {$v$}; \node (x) at (0,1.45) {$x$};
  \node (t) at (2,1.45) {$t$}; \node (p) at (2,-.75) {$p$};
  \node (q) at (3,.35) {$q$}; \node (d) at (4,1.45) {$d$};
  \node (c) at (4,-.75) {$c$};
  \draw[end] (a)--(u)--(v)--(a) (b)--(w)--(v)--(b) (u)--(w)
             (d)--(t)--(q)--(d) (c)--(p)--(q)--(c) (t)--(p);
  \draw[spoke] (u)--(x)--(t) (w)--(x)--(p) (w)--(p);
\end{tikzpicture}
\caption{Three-triangle middle with cross \(wp\), shown with bare arms.
The end triangles are \(uvw,pqt\) and the middle bags are \(uwx,wxp,xpt\).
A private arm replaces its two bare spokes by the module described in the text.}
\label{fig:corridor}
\end{figure}

We use two class-wide premises. Both apply to the input and to any
exact intermediate network in the displayed domain.

\Needspace{11\baselineskip}
\begin{assumption}[Synchronized preferred minimizers]\label{ass:claw}
For every normalized strict corridor in the stated class, choose any one
full minimizer on each of its eight preferred rows. Write
\(L_{abcd}\) and \(R_{abcd}\) for the selected triples \(uvw\) and \(pqt\).
For that same selection there are maps \(L,R:\bit^2\to\bit^3\) such that
\[
 L_{abcd}=L(ab),\qquad R_{abcd}=R(cd)
 \quad\text{on every preferred row.}
\]
Each image is a cube vertex and its three single-bit neighbors.
The left map works for both fixed values of \(d\), and the right map
for both fixed values of \(b\). Every choice among tied minimizers is allowed.
\end{assumption}

In the given vertex and bit labels, the network fixes both maps.
Indeed, each \(ab\) occurs on two distinct preferred rows. Fix a minimizer
on the second row and pair it with any minimizer on the first.
Extend this pair to a selection on all eight rows. Assumption~\ref{ass:claw}
forces the two left triples to agree. Holding the first row fixed then
gives the same conclusion for every minimizer on the second.
The identical argument with \(cd\) fixes each right triple. Other hidden
coordinates can still tie.

We use Assumption~\ref{ass:claw} as a hypothesis throughout the class,
including after a first arm removal. PS-01 gives a conditional derivation
from four earlier ternary inputs by applying them to slices of the primitive response
\(f\). Each inherits a strict parity gap. Proposition~2.1(1)--(4) of
\cite{parity} identifies the four inputs: arm compression on a compatible
pair, the exclusions for observed pairs and observed-containing separators,
the three-component book exclusion, and the central-triangle claw. For the
last input PS-01 uses the fixed-triangle argument \emph{in the proof} of
Lemma~12.6 of \cite{ternary} for arbitrary chosen preferred optimizers.
That ternary input allows arbitrary arm interiors on the prescribed
interfaces. The corridor domain here is the one defined above.
The fixed-triangle claw lemma and Section~2 of
\nolinkurl{support/corridor/studies/e51/premises/PS01_R2.md}
give the every-selection statement and its synchronization across slices.
The four upstream inputs retain their stated assurance.

Set the two hidden centers to \(000\) and preferred parity to even.
At an arm separator two preferred assignments with opposite values of
its observed bit cannot use the same pin: swapping the arm interiors
would give two unpreferred assignments with the original total energy.
Each projected claw has one double fiber and two singleton fibers.
The double fiber must therefore use one value of the corresponding
boundary bit, since each bit value occurs on two labels. This gives the
following left-core labeling after placing the left center at \(ab=00\).
At the right use the same map on \(cd\) when its center is \(00\).
When the repeated label groups differ, put the right center at \(01\)
and apply the map to \(cd\mathbin{\mathrm{xor}}01\).
These boundary normalizations can be made with the preferred parity
kept even by choosing the complements jointly on the two ends.

\begin{center}
\begin{tabular}{c|cccc}
local label & \(00\) & \(01\) & \(10\) & \(11\)\\
\midrule
selected core & \(000\) & \(001\) & \(100\) & \(010\)
\end{tabular}
\end{center}

Projecting out the shared inner pole gives two complementary labels
at the repeated root state \(00\). The other two labels use its two
distinct single-coordinate neighbors. We refer to the two cases as
\emph{coincident} or \emph{different} repeated groups, according to the
parity of their local labels on the two ends.

\paragraph{Finite-sector exclusions.}
The end-reduction premise is the set of ten exact real-arithmetic
exclusions recorded in E51, including the two same-end outer-bypass
cases. Section~\ref{sec:end} describes their physical scope and states
the end configurations they cover. Their recorded UNSAT answers
depend on the solver.

\Needspace{8\baselineskip}

\begin{theorem}[Conditional shortest-corridor compression, SC-01]
\label{thm:shortest}
Under Assumption~\ref{ass:claw} (synchronized preferred minimizers) throughout the stated class and the E51
finite-sector premise, every
normalized shortest corridor above with a strict parity gap has a
realization with at most \(19\) genuine pair scopes and ordinary
treewidth at most two. Its cells are nonnegative rationals. It preserves
all sixteen absolute boundary costs and the original \(C\), with zero
added baseline. Either preferred parity and tied minimizing assignments
are allowed.
\end{theorem}
The end-reduction step preserves the selected minimizers. The last one-arm
handoff applies the class-wide assumption afresh to the intermediate
network and may reselect minimizers.
The finite case analyses in the arm-removal proof use the supplied E71--E73
exact rational certificate checkers. The separate E51 exclusions rely on
exact solver verdicts.

\section{Separators and the arm replacement test}
\label{sec:reduction}

\paragraph{The parity exchange.}
Gauge the preferred parity to even by complementing a boundary bit when
needed. The preferred rows form two rectangles, with the left and right
label parities matching. Fix the common choice of preferred minimizers.
If a separating pair state occurred in both rectangles, the two
minimizers would agree on the separator. Exchanging their suffixes
preserves the sum of the two energies, including all separator costs.
Write \(i,j\) for the preferred rows and \(\tilde i,\tilde j\) for
the crossed unpreferred rows. The swap yields the impossible chain
\[
 F_i+F_j\ \ge F_{\tilde i}+F_{\tilde j}\ \ge F_i+F_j+2\gamma .
\]
Choosing tied optimizers does not change either inequality.

On either end the claw projects onto its two roots as a repeated state
and two distinct single-coordinate neighbors. One complementary observed
label pair gives the repeated state. The other gives the two neighbors.
A cut with a left and a right root is impossible. If the two repeated
groups coincide, the rectangles use a singleton and all four cut states.
If they differ, the rectangles each fix a different root coordinate and
take both values of the other. In both cases the rectangles would share
a state. A triangle step changes one member of the active pair, so at
least three steps are needed to go from \(uw\) to \(pt\) without a mixed
cut. The three-step form is \(uw,wx,xp,pt\) up to relabeling.
The projections also fix the middle bit. In the \(wp\) placement,
the two preferred rectangles use disjoint states at \(wx\). In the
rectangle with repeated left roots, \(w=0\) on all four rows. In the
other rectangle there is a nonrepeated left label for which \(w=0\).
Thus the two corresponding sets of \(x\)-values are nonempty
disjoint subsets of \(\bit\), so each is a singleton. Complement \(x\)
to give the repeated-left rectangle value 0. Apply the same argument
at \(xp\). For different repeated groups, the entire other rectangle
then has \(x=1\). For coincident groups, any row in the other rectangle
with \(w=0\) or \(p=0\) has \(x=1\). Only \(w=p=1\), row \(0110\) in
the displayed gauge, can have either value. For a different cross
placement the same argument uses its two incident root coordinates.

\paragraph{Floors and attainment.}
Temporarily set aside a private arm and its owned pole-pair table. For a
three-terminal state \(s\), let \(A_s\) be the old minimized arm cost and
let \(R_i(s)\) be the minimum cost of the outside with the terminals
clamped. Here \(s\) is consistent with \(i\) if its observed bit agrees.
Define
\begin{equation}
 \ell_s=\max\bigl(0,\max_{i\text{ consistent with }s}(f_i-R_i(s))\bigr),
 \qquad E_i=\{s\text{ consistent with }i:\ell_s+R_i(s)=f_i\}.
 \label{eq:floor}
\end{equation}
For each consistent \(i\), \(f_i\le A_s+R_i(s)\). Since \(A_s\ge0\),
it follows that \(\ell_s\le A_s\).
A replacement profile \(B\) preserves every row exactly when
\(B_s\ge\ell_s\) for all \(s\) and each \(E_i\) contains a site with
\(B_s=\ell_s\). The floors rule out a decrease. The contact in each row
gives an assignment attaining its old minimum. An old attaining site
satisfies \(A_s=\ell_s\). A clipped floor can create a new contact.

Here a \emph{site} is one of the eight terminal assignments for the arm
under examination. We use the order \((a,u,v)\) on the left and
\((c,p,q)\) on the right when those arms are displayed. We relabel to the
left convention when applying a reflected proof. Two sites satisfy
\(s\sim j\) if they differ at one coordinate. Their parity banks are
\(\evenodd=\{0,3,5,6\}\) and \(\odd=\{1,2,4,7\}\). The clipping in
\eqref{eq:floor} takes a maximum with zero. A floor may also be below
the old cost without being zero. A cut is activated when the specified
bank or neighbors are all clamped at their floors.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={circle,draw,inner sep=2.3pt,minimum size=16pt,fill=white},basic/.style={black!75},even/.style={fill=blue!10},odd/.style={fill=orange!12}]
\node (a) at (0,1.38) {$a$};
\node (r) at (1.1,1.38) {$r$};
\node (u) at (0,0) {$u$};
\node (v) at (1.1,0) {$v$};
\draw[basic] (a)--(r)--(v) (r)--(u) (u)--(v);
\draw[blue!55!black,thick] (a)--(u);
\begin{scope}[xshift=4.6cm]
\node[even] (s0) at (0,1.45) {\small 0}; \node[odd] (s1) at (1.5,1.45) {\small 1};
\node[odd] (s2) at (0,0) {\small 2}; \node[even] (s3) at (1.5,0) {\small 3};
\node[odd] (s4) at (.55,2) {\small 4}; \node[even] (s5) at (2.05,2) {\small 5};
\node[even] (s6) at (.55,.55) {\small 6}; \node[odd] (s7) at (2.05,.55) {\small 7};
\draw[basic] (s0)--(s1)--(s3)--(s2)--(s0) (s4)--(s5)--(s7)--(s6)--(s4)
             (s0)--(s4) (s1)--(s5) (s2)--(s6) (s3)--(s7);
\end{scope}
\end{tikzpicture}
\caption{Left, a private arm with outer bypass \(au\) and owned pole-pair table \(uv\).
Right, the terminal cube in binary \((a,u,v)\) order. An edge fixing two
coordinates receives the corresponding cell of the pair table.
Blue sites form the even bank and orange sites form the odd bank.}
\label{fig:cube}
\end{figure}

\begin{lemma}[Packing a triangle]
\label{lem:packing}
Fix a set \(S\) of terminal sites. Three nonnegative pair tables can
meet all floors with equality at \(S\) if and only if the following
conditions hold.
\begin{enumerate}
\item If a whole parity bank lies in \(S\), its floor sum is at least the
floor sum of the other bank.
\item If all three neighbors of a cube corner lie in \(S\), their floor
sum is at least the floor of the corner.
\end{enumerate}
For rational floors the tables can be chosen rational.
\end{lemma}
\begin{proof}
A cell of a pair table contributes to the two corners of an edge of
the three-cube. Thus \(B\) is the weighted degree vector for twelve
nonnegative edge weights. Impose lower degree bounds \(\ell\) on both
parity banks and impose upper degree bound \(\ell_s\) on \(S\).
The lower-bound circulation criterion \cite{hoffman} requires that
every cut have total incoming lower bound at most total outgoing upper
bound. Direct all cube edges from even to odd, add arcs from a source
to each even site and from each odd site to a sink, and add an
unbounded return arc from sink to source. The vertex bounds go
on the source and sink arcs.

For a cut containing neither source nor sink, a finite outgoing upper
bound requires all odd neighbors of its even sites to lie inside the cut.
Its demand is precisely the sum of lower bounds at those even sites,
which must fit the upper bounds on their odd neighbors.
If any of those neighbors lies outside \(S\), its capacity is unbounded
and the cut imposes no restriction.

For a cut containing both source and sink, the complement gives the transposed inequality from odd
sites to their even neighbors. A cut with the sink but without the
source has an unbounded return arc, while one with the source but
without the sink has zero incoming lower bound. Thus it suffices
to test the lower demand of each subset of one bank against the
upper capacity of its neighbors.

Singletons give the neighbor condition. Two or more vertices of one
bank have the entire opposite bank as neighbors. The lower bounds are
nonnegative, so the only new test is the full-bank condition. Rational
capacities give a rational flow, whose weights give the cells.
\end{proof}

The old arm satisfies \(A_s\le\sum_{j\sim s}A_j\).
Take minimizing assignments at the three neighbors of \(s\) and form
their coordinatewise majority. It gives \(s\) on the terminals.
Every selected pair cell at that assignment occurs in at least one
of the three minimizing assignments: the two coordinate majorities
have at least one input assignment in common. Nonnegativity then bounds its
energy by the sum of the three energies. Hence every activated
neighbor cut passes if its neighbors are clamped at old contacts.
If the two floor sums tie, old contacts suffice. If the smaller bank
contains a site that is never the sole old contact for a row, choose
old contacts avoiding that site. This passes the bank and neighbor
tests. Thus failure forces all sites of the smaller bank to be old
attaining sites, with each sole for at least one row.

For replacement, restrict to sets \(S\) that meet every \(E_i\).
The lemma then gives a test over at most \(2^8\) clamping sets.
A successful replacement installs the triangle on the original
three terminals and attaches it at the original pole pair. This
keeps the width-two decomposition. In particular the local profile
criterion is algebraic and the width conclusion uses this attachment.

\section{End simplification and one-arm removal}
\label{sec:end}

The arm test first reduces the number of private bits at each end.
In the coincident sector it removes all private bits. In the
different-group sector it may leave one outer bypass at each end.
One remaining private bit is handled by the one-arm result below.
With two private bits on opposite ends, the joint step in
Section~\ref{sec:joint} handles the case where both fixed-outside tests fail.

\paragraph{The exact finite-sector premise.}
Orient the left arm under test as \((a,u,v)\), with \(u\) its outer root
and \(v\) the shared inner pole. Include the owned \(uv\) table in its
minimized cost \(A(a,u,v)\). Let \(D(b,v,w)\) be the other left arm's
minimized cost with its owned \(vw\) table, and \(G_j(u,w)\) the
conditional cost of \(uw\), the middle, and the far end at right label
\(j=2c+d\). Then the outside cost is
\[
 R_{(a,b,c,d)}(a,u,v)=\min_w\{D(b,v,w)+G_j(u,w)\}.
\]
Every physical source gives these nonnegative conditional costs. In the
two broad odd-bank systems the entries of \(D\) and \(G\) are free
nonnegative reals. The two inner-bypass systems keep the literal other
left arm and allow \(G\) to be free. The six shortest-specific systems
keep the literal middle and require the prescribed right root and
middle-bit choices to attain the \(G\) minima in the preferred rows.
They allow the sixteen right-end costs at clamped \((c,d,p,t)\) to be
independent nonnegative reals. These are relaxations because conditional
minimization in a physical source supplies admissible values.

We use the exact assertions in the ten systems specified in
Table~\ref{tab:end-sectors}. The equations bind the primitive minima,
the floors, and the preferred attainment conditions. For a finite
minimum gate \(z=\min_k z_k\), impose all \(z\le z_k\) and require
equality for at least one \(k\). A maximum gate reverses the
inequalities. Scaling the primitive cells and their conditional costs
allows the strict gap to be set to one for the exclusion. This
rescaling is only for the query. The replacement uses original units
and preserves the original separate \(C\).

The prescribed clamped sites are \(000,101,110\) in order \((a,u,v)\).
These are the three projections of the normalized claw and are old
attaining sites. For each candidate clamp containing them, a failure
means that some observed row has no floor contact in the clamp or an
activated cut in Lemma~\ref{lem:packing} fails. The encoding first
requires a strictly deficient bank. Every site in that bank outside
the prescribed three must be the sole old attaining site of some row.
Indeed, otherwise choose old contacts which avoid that site, and add
the three prescribed sites. This avoids clamping the whole deficient
bank and preserves the neighbor inequalities by the old-arm majority
bound. It gives a successful clamp. A tied bank also admits an
old-contact clamp. The failure query then tests every relevant clamp
against the actual floor contacts, so newly available contacts and ties
are retained. For two arms, both failures are tested against the
same source and response. The individual floors and clamp tests use
each arm's own terminals.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}p{.30\linewidth}p{.20\linewidth}X@{}}
\toprule
Configuration at the tested end & Repeated groups & Excluded failure system \\
\midrule
One tested bypass of either location, with any other arm &
  Either & Odd bank: \nolinkurl{odd_inner}, \nolinkurl{odd_outer}. \\
Inner bypass with a bare companion or an outer bypass &
  Either & Even bank: \nolinkurl{inner_bare}, \nolinkurl{inner_outer}. \\
Outer bypass with a bare companion &
  Coincident & Even bank: \nolinkurl{same_outer_cross},
  \nolinkurl{same_outer_other} for the two cross placements. \\
Two inner bypasses &
  Coincident or different & Simultaneous even-bank failure:
  \nolinkurl{same_two_inner}, \nolinkurl{different_two_inner}. \\
Two outer bypasses &
  Coincident or different & Simultaneous even-bank failure:
  \nolinkurl{same_two_outer}, \nolinkurl{different_two_outer}. \\
\bottomrule
\end{tabularx}
\caption{End-removal exclusions. Each name identifies a file
in the supplied E51 study's \texttt{queries/} directory (suffix
\texttt{.smt2}). The physical-to-system reduction is written above.
In \texttt{studies/e51/}, the function \texttt{probe} in
\texttt{search.py} builds the systems. The driver \texttt{verify\_sectors.py}
regenerates them with \texttt{failure="full"}. The exclusions use the solver verdicts.}
\label{tab:end-sectors}
\end{table}

In a same-type double-arm case, exchange the left observed labels
and their outer roots to place the cross on \(w\). When testing an
end in the other orientation, also exchange the two sides. The right
cross can always be placed on \(p\) by a paired swap of the right
labels and right roots. In the different-group gauge this swap changes
the right claw index \(j\mathbin{\oplus}1\) to
\(j\mathbin{\oplus}2\). Complementing both right observed bits maps \(j\)
to \(j\mathbin{\oplus}3\), restoring the former convention while
preserving total preferred parity. Here \(\oplus\) acts on the binary
digits of an index. The single-outer coincident tests keep the two
possible left cross placements separate.

\paragraph{Coverage of the end cases.}
A private arm with no bypass is included by giving it an identically
zero inner-bypass table. None of the queries requires a genuine bypass
interaction. The old \(a\!-\!r\), \(r\!-\!u\), and \(r\!-\!v\)
scopes and the pole-pair \(uv\) then fit in the bags \(uvr,avr\),
joined to the rest at \(uv\). The new allowed scope changes neither
energy nor genuine count. This covers the no-bypass case using the
same tests. The optional E6 channel argument and E25 switchable-triangle
rewrite recorded in E51 give a separate route for eligible configurations.

If both arms are bare, leave the end alone. If only the inner bypass
remains, remove it. In a mixed pair remove the inner bypass first.
For two arms of the same type, simultaneous fixed-outside failure
would force both deficient banks to be even by the first row of
Table~\ref{tab:end-sectors}. The last two rows exclude those even-bank
failures. Thus at
least one fixed-outside removal succeeds. After each removal the
clamped old sites preserve the selected preferred end and middle
states. The new arm triangle is attached on the same pole pair.
One can therefore repeat these arguments in the same sector.
In the coincident sector the two single-outer tests remove a last outer
bypass. This gives bare ends on both sides. In the different-group
sector these exclusions leave at most one outer bypass per end.
With just one overall, the cross either meets its outer pole or meets
the other root. With one on each end, the joint step gives a first
removal even when the two fixed-outside tests fail.

The original E51 study and its component review solved all ten
systems with Z3 5.3.1. The review independently reconstructed
\texttt{odd\_inner}, \texttt{inner\_bare}, and
\texttt{different\_two\_outer} and solved those systems as well.
The later two-arm review reconstructed and solved the two same-end
outer systems with Z3 4.13.3.0. These runs are archived solver evidence.
The Revision 5 reviewer reports rerunning all ten under both Z3 5.3.1
and 4.13.3.0, and finding all ten relaxed controls satisfiable after
removing the failure conditions. The author's Revision 6 receiving
workflow reran the ten frozen queries under Z3 5.3.1. Their UNSAT verdicts have no separately checked proof objects.

\begin{lemma}[One remaining outer-bypass arm]
\label{lem:onearm}
Suppose the normalized shortest corridor has bare arms at \(b,c,d\)
and a private arm at \(a\), with private bit \(r\) and outer bypass \(au\).
After end and arm relabeling, let the cross be \(up\) or \(wp\).
Suppose its primitive response has a strict parity gap, and apply the
synchronized end-claw premise to this network. In either repeated-group
sector there is a replacement of treewidth at most two on nineteen listed scopes.
It deletes \(ar,ur,vr\), adds \(av\), and rebuilds the triangle \(au,av,uv\).
It leaves the other tables fixed except for a possible change of the two
spokes at one right observed vertex. This vertex is \(d\) for the \(wp\)
cross and may be \(c\) or \(d\) for the \(up\) cross. All sixteen absolute
costs and the separate \(C\) are preserved with nonnegative rational
cells and zero added baseline. Tied optimizers and additive or zero
listed scopes are allowed.
\end{lemma}

\begin{proof}
\emph{The three preferred patterns.}\enspace
Choose the same preferred optimizer for the two end applications.
Complement bits to put preferred parity at even, both claw centers at
zero, and the left center label at \(ab=00\). The left triples \(uvw\)
in local label order \(00,01,10,11\) are \(000,001,100,010\). Indeed,
the two singleton fibers of a projected claw must have the same
observed bit and the double fiber the opposite bit, because each bit
value occurs twice and the arm separator decodes that bit by parity
exchange. This gives the two XOR decoders for \(a,b\) and fixes the
order shown. The right triples \(pqt\) have the same order after
translating \(cd\) by the center label. A simultaneous complement of
\(c,d\) lets the right center label be \(00\) in the coincident sector
or \(01\) in the different-group sector.

Let \(\kappa=u\) for \(up\) and \(\kappa=w\) for \(wp\). The middle
separators are \(\{\kappa,x\}\) and \(\{x,p\}\). At the first cut the
left repeated rectangle has \(\kappa=0\), and the other rectangle
contains a left label with \(\kappa=0\). The parity exchange forces a
single \(x\)-value on the repeated rectangle, since an assignment
with \(\kappa=0\) in the other rectangle must avoid all its separator
states. Complement \(x\) to make that value zero. The right cut
gives the same restriction for the right repeated rectangle. If the
groups differ, it forces \(x=1\) on the other rectangle. If they
coincide, only the row \(\kappa=p=1\) can depart from \(x=1\) there.
It is row 6 for \(wp\) and row 10 for \(up\).
Table~\ref{tab:onearm-patterns} lists the resulting words. In each
pattern, for \(ab=00,01,10,11\) the selected left triples \(uvw\)
are the binary integers \(0,1,4,2\), respectively.
The archived pattern replays also check the exchanges excluding the
nine alternatives among the twelve projected leaf-swap candidates.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Pattern & Cross \(wp\) & Cross \(up\)\\
\midrule
Coincident, exceptional \(x=1\)
  & \(0,4,19,25,67,73,32,36\) & \(0,4,19,25,67,73,32,36\)\\
Coincident, exceptional \(x=0\)
  & \(0,4,19,24,67,73,32,36\) & \(0,4,19,25,67,72,32,36\)\\
Different repeated groups
  & \(2,8,17,21,65,69,34,40\) & \(2,8,17,21,65,69,34,40\)\\
\bottomrule
\end{tabular}
\caption{Selected hidden words \(uvwpqtx\), as integers, in preferred
row order \(0,3,5,6,9,10,12,15\). These are patterns 0000, 0001,
and 0010 in the one-arm archives, abbreviated 00, 01 and 10, respectively,
in E73. The private bit has already
been minimized.}
\label{tab:onearm-patterns}
\end{table}

\noindent\emph{An odd floor deficit cannot cause failure.}\enspace
Let \(s=(a,u,v)\) and write the old cost minimized over \(r\) as \(A_s\)
on the arm and its owned table \(uv\). Let \(U_b(b,v,w)\) sum the
\(bv,bw,vw\) costs. The remaining factor \(U_{cd}(c,d,u,w)\) owns \(uw\),
the middle costs and the right end, minimized over \(p,q,t,x\).
For either cross the sum of \(U_b\) and \(U_{cd}\), minimized over \(w\), gives the
outside cost \(R_i(s)\) in \eqref{eq:floor}. For \(h=(u,v,w)\),
write
\[
 V(i,h)=A_{(a,u,v)}+U_b(b,v,w)+U_{cd}(c,d,u,w).
\]
Every \(V(i,h)\) is at least \(f_i\), and at the selected triple \(h_i\)
of a preferred row it equals \(f_i\). The proof allows the entries of
\(A,U_b,U_{cd}\) to be independent nonnegative reals.

The cube banks are \(\evenodd=\{0,3,5,6\}\) and
\(\odd=\{1,2,4,7\}\). A failure with the odd bank deficient would
force every odd site to be a sole old attaining site for some row.
The preferred attainers also fix sites \(0,5,6\) at their old costs,
so of the eight floors only \(\ell_3\) can differ from \(A_3\).
Write \(D_A=\sum_{s\in\evenodd}A_s-\sum_{s\in\odd}A_s\).
The even-minus-odd floor sum is \(D_A-A_3+\ell_3\).
Here \(\ell_3\) is the maximum of zero and the sixteen terms
\(A_3+f_i-V(i,h)\) for \(i=0,\ldots,7\) and \(h=6,7\).
For every candidate indexed by \((i,h)\),
Table~\ref{tab:onearm-exchanges} gives the pair multiset \(X\) and
preferred-row multiset \(Y\) for the identity
\[
 D_A+\sum_{(k,\ell)\in X}V(k,\ell)
   =V(i,h)+\sum_{j\in Y}V(j,h_j).
\]
For the zero candidate the corresponding identity is
\[
 D_A-A_3+A_7+\sum_{(k,\ell)\in X}V(k,\ell)
   =\sum_{j\in Y}V(j,h_j).
\]
For instance, in the \((0,6)\) identity the four terms of \(X\)
contribute arm sites \(2,1,7,4\), canceling the four negative
terms in \(D_A\). The right contributes sites \(3,0,6,5\).
Both sides have the same four \(U_b\)-entries, indexed by
\(000,110,010,101\), and the same four \(U_{cd}\)-entries, indexed by
\(0110,0000,0010,0101\). Thus
\[
 D_A+f_0-V(0,6)\le f_0+f_5+f_9+f_{12}-f_1-f_4-f_8-f_{13}
 \le -4\gamma.
\]
For each other \((i,h)\) use \(V(k,\ell)\ge f_k\) and
\(V(j,h_j)=f_j\). Cancel \(f_i\) when \(i\) occurs in \(X\).
Otherwise add the preferred \(f_i\) on the right. Four unpreferred
minima are subtracted from four preferred minima. The zero candidate
subtracts three unpreferred minima from three preferred minima,
and also subtracts \(A_7\ge0\). Hence
\(D_A-A_3+\ell_3\le-3\gamma\), contradicting an odd floor deficit.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Floor candidate & Pairs \((k,\ell)\) in \(X\) & Rows in \(Y\)\\
\midrule
zero      & \((1,4),(7,2),(13,1)\)              & \(5,9,15\)\\
\((0,6)\) & \((1,4),(4,2),(8,6),(13,1)\)       & \(5,9,12\)\\
\((0,7)\) & \((1,3),(4,5),(11,0),(14,6)\)      & \(5,10,15\)\\
\((1,6)\) & \((1,4),(7,2),(11,2),(13,1),(13,6)\) & \(5,9,15,15\)\\
\((1,7)\) & \((1,3),(2,4),(8,0),(13,5),(13,6)\)  & \(5,9,10,12\)\\
\((2,6)\) & \((2,4),(7,2),(11,2),(13,1),(13,6)\) & \(5,9,15,15\)\\
\((2,7)\) & \((1,3),(2,4),(8,0),(13,6),(14,5)\)  & \(5,9,10,12\)\\
\((3,6)\) & \((1,4),(4,2),(11,0),(11,6)\)       & \(0,9,15\)\\
\((3,7)\) & \((1,4),(7,2),(11,7),(13,1)\)       & \(5,9,15\)\\
\((4,6)\) & \((1,4),(4,2),(8,4),(11,0),(13,6)\) & \(0,9,9,15\)\\
\((4,7)\) & \((4,5),(7,2),(11,0),(13,3),(13,6)\) & \(5,9,15,15\)\\
\((5,6)\) & \((1,4),(4,2),(11,0),(14,6)\)       & \(0,10,15\)\\
\((5,7)\) & \((1,4),(4,2),(13,7),(14,1)\)       & \(6,9,12\)\\
\((6,6)\) & \((1,4),(4,2),(11,0),(14,6)\)       & \(0,9,15\)\\
\((6,7)\) & \((1,4),(4,2),(14,1),(14,7)\)       & \(6,9,12\)\\
\((7,6)\) & \((1,4),(7,2),(11,0),(11,4),(13,6)\) & \(3,9,9,15\)\\
\((7,7)\) & \((7,2),(7,5),(11,0),(13,3),(13,6)\) & \(5,9,15,15\)\\
\bottomrule
\end{tabular}
\caption{The seventeen factor exchanges. Triple indices encode \(uvw\)
in binary. Each list includes multiplicity. The zero candidate is
the zero term in the maximum defining \(\ell_3\).}
\label{tab:onearm-exchanges}
\end{table}

\noindent\emph{Even deficiency and the site-1 test.}\enspace
Use the fixed-outside replacement whenever Lemma~\ref{lem:packing}
supplies one. Otherwise the even bank is deficient.
Each even site is sole for some row. A row whose only old attaining
site is 3 is called displaced here. No preferred row is displaced,
because the selected preferred sites lie in \(\{0,5,6\}\). Site 3 has
\(a=0\), leaving unpreferred rows \(1,2,4,7\). For each row there are
\(2^5=32\) projected assignments with site 3, since
\(w,p,q,t,x\) remain free. A projected word \(z\) below encodes
\(abcd uvwpqtx\) in that order, without the private bit.
Let \(M(z)\) be its old minimized cost minus \(f_{i(z)}\). For a
compatible row and site, let \(m_{i,s}\) be the least such margin.
Write \(e_s=\min(A_s,\min_i m_{i,s})\), so \(\ell_s=A_s-e_s\).
Site 1 can replace site 3 for a displaced row \(i\) if \(m_{i,1}\)
is at most \(A_1\), at most all competing margins at site 1, and at
most both
\[
 K_0=A_1+A_2+A_4-A_0,\qquad K_5=A_1+A_4+A_7-A_5.
\]
If the test works for all displaced rows, their common contact is
site 1. Select it and old attaining sites off 3 for the other rows.
The bank cut passes because the smaller bank omits 3. When all
neighbors are selected, the bounds by \(K_0,K_5\) handle sites 0
and 5. At site 3, even deficiency gives
\[
 \ell_1+\ell_2+\ell_7>
 \ell_0+\ell_3+\ell_5+\ell_6-\ell_4\ge\ell_3,
\]
where the second inequality uses
\(\ell_4\le A_4\le A_0+A_5+A_6=\ell_0+\ell_5+\ell_6\).
Every other applicable neighbor cut involves old attaining neighbors
only, so the old majority bound proves it.

The exact branch checks examine all \(4\cdot32=128\) possible sole
words per cross and pattern. They impose the preferred equalities,
nonnegative cells, all old assignment lower bounds, the strict
parity gap and even deficit, zero margin of the selected word,
and strict margins off site 3 in its row. For the minimized arm
the common inequalities include both upper bounds from \(r=0,1\).
When a proof uses a reverse bound, it exhausts the \(2^8=256\)
possible choices of a minimizing private bit, one per site.
A tie admits either bit. Exact cancellation in the contradiction
records leaves the cases in Table~\ref{tab:onearm-even}.
The site-1 inequalities above, or their specific exceptions, are read
from the corresponding contact records. For example, in the
\(wp\) coincident \(x=1\) pattern, 124 choices fail with the common
upper bounds and words 227 and 361 fail with the minimizing-bit
conditions. The remaining words 608 and 996 both pass the
site-1 test, including when both displaced rows occur together.

\begin{table}[tbp]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Cross and pattern & Surviving row-to-word lists & Repair\\
\midrule
\(wp\), coincident \(x=1\) & \(4\mapsto608,\ 7\mapsto996\) & site 1\\
\(wp\), coincident \(x=0\) & none & original outside\\
\(wp\), different & \(1\mapsto225,\ 2\mapsto357,\ 4\mapsto610,\ 7\mapsto1000,1001\) & site 1 or \(d\)\\
\(up\), either coincident & \(4\mapsto608,\ 7\mapsto996\) & site 1\\
\(up\), different & \(4\mapsto610,618,\ 7\mapsto1000,1001,1017\) & site 1, \(d\) or \(c\)\\
\bottomrule
\end{tabular}
\caption{One-arm even-deficiency branches. The coincident \(x\)-value
is the value on the exceptional row. The words are candidates remaining after the archived exclusions
at the displaced row's sole old site 3.}
\label{tab:onearm-even}
\end{table}

\noindent\emph{Withdrawal and the remaining contacts.}\enspace
For \(wp\) in the different-group case the site-1 test handles
rows \(1,2,4\). If row 7 is displaced, use the \(d=1,q=1\) line
of the additive profile \(T_{dq}(d,q)+T_{dt}(d,t)\), for both
values of \(t\). The decrease \(\delta\) is the minimum of eight
strictly positive margins at row 7, site 0, \(q=1,t=0\). The archived
margin implications prove that each profile entry on the line and
each affected word margin is at least \(\delta\).
The eight defining words fix \(t=0\), as in the E70/E71 repair. The
margin bounds cover the other eight row-7, site-0 words with \(q=t=1\).
Consequently the minimum over all sixteen words in this same network
equals the eight-word minimum. Section~5.3 defines its paired-arm
minimum over both values of \(t\) from the outset.

For \(up\) with different repeated groups, evaluate the old margin
\(M(z)\) at the two stationary projected words. Write \(Q\) for
\[
       m_{4,1}\le M(936),\qquad m_{4,1}\le M(938).
\]
The old-contact comparisons leave only these two stationary rivals when
the row-4 attainer is 610 (see \texttt{notes/E72.md} in the corridor support). Choose
any surviving attainer per displaced row. In Table~\ref{tab:onearm-repair}, \(d\) means
withdraw \(\delta_d\) on \(d=q=1\) for both \(t\), and \(c\) means
withdraw \(\delta_c\) on \(c=0,q=1\) for both \(p\). Here
\(\delta_d\) is the eight-margin minimum just defined, and \(\delta_c\)
is the minimum of the eight old margins at row 4, site 0, \(p=0,q=1\).
In either strict-failure case that calls for the \(c\) repair, C-BANK
bounds the other eight margins at this row and site with \(p=q=1\)
below by \(\delta_c\). Thus the minimum over both values of \(p\)
is again \(\delta_c\).

\begin{table}[htbp]
\centering
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.14\linewidth}
>{\raggedright\arraybackslash}p{.35\linewidth}
>{\raggedright\arraybackslash}X@{}}
\toprule
Displaced rows & Test & Repair and certificate family\\
\midrule
4 only & 618, or 610 with \(Q\) & Site-1 floor contact, fixed outside, zero withdrawal.\\
4 only & 610, either comparison fails strictly & \(c\); C-BANK gives capacity and affordability. Row 4 attains at site 0.\\
7 only & Any of 1000, 1001, 1017 & \(d\); BANK gives capacity and affordability. Row 7 attains at site 0.\\
4 and 7 & \(Q\) holds (automatic for 618, or with 1001 or 1017) &
\(d\); BANK and MIX repair row 7 at site 0 and row 4 at site 1.\\
4 and 7 & 610 and 1000, either comparison fails strictly &
\(c\); C-BANK and C-MIX repair row 4 at site 0 and row 7 at site 1.\\
\bottomrule
\end{tabularx}
\caption{One-arm repair by displaced-row set for cross \(up\) and different repeated groups.}
\label{tab:onearm-repair}
\end{table}

For a selected row-4 word, the CONTACT premises impose no condition
on displacement at row 7. Their site-1 comparisons therefore also apply
when both rows are displaced, with the two possible exceptions in \(Q\)
for word 610. The BANK records
bound both entries of the chosen line and every margin
on it. C-BANK does so separately under each strict failure. For two
displaced rows the six MIX records control the moving rivals on \(d\);
MIXED-EXTRA proves the exceptional stationary comparisons for 1001 and 1017.
The two C-MIX records control the remaining row-7 contact on \(c\).
These are the comparisons used for \(e\) below. Equality satisfies
\(Q\) whenever the other inequality also holds.

In either allowed line move, the decrease preserves additivity and
nonnegativity. An additive nonnegative slice splits into its row
minima and the residual column costs, all nonnegative. Every old
zero margin is off the line because \(\delta>0\) and every affected
margin is at least \(\delta\). With the old arm fixed, the displaced
row used to define \(\delta\) gains a zero margin at site 0.
Let \(M'(z)\ge0\) be the margins after the line move and put
\(H=\sum_{s\in\odd}A_s-\sum_{s\in\evenodd}A_s>0\).
When no other displaced row remains, raise only \(A_3\) by \(H\).
Otherwise put
\[
 e=\min(A_1,\min_{s(z)=1}M'(z)),\qquad
 A'_1=A_1-e,\qquad A'_3=A_3+H-e,\qquad
 A'_s=A_s\quad(s\ne1,3).
\]
The mixed-contact records give \(\min_{z:i(z)=i,\ s(z)=1}M'(z)=e\)
for every other displaced row, \(e\le H,K_0,K_5\), and the
site-3 lower bounds \(e\le H+M'(z)\). They compare stationary
and affected words at site 1 separately, canceling the common
decrease when both words are on the line. Every old attainer off 3
keeps its margin zero. In particular an old attainer at 1 forces
\(e=0\). The new profile balances the banks, keeps the cuts at
0 and 5 by the stated bounds, and reduces the cut at 3 to the old
majority inequality at its antipode 4. Site 6 is opposite site 1
on the cube and its neighbor sum stays the same. Each odd site's
neighbor sum can only rise,
and its own value can only fall. Lemma~\ref{lem:packing} now
supplies the nonnegative triangle.

Rational entries and rational flow give rational target cells.
Splitting the right profile and replacing the arm preserve \(C\).
Width at most two follows by attaching the replacement at \(uv\),
or by the elimination orders \(abcdvuwqptx\) for \(wp\) and
\(abcdvwuqptx\) for \(up\).
\end{proof}

The one-arm branch and evidence locators are E71 \nolinkurl{PROOF.md},
Sections 1--3, including the historical E70 R1 margin implications,
and E72 \nolinkurl{PROOF.md}, the source and premise section through
the even-deficient cases. E72 \nolinkurl{CERTIFICATES.md} maps
the old-contact, line-capacity and mixed comparisons to their
exact records, including \nolinkurl{SOLE}, \nolinkurl{CONTACT},
\nolinkurl{BANK}, \nolinkurl{C-BANK}, \nolinkurl{MIX}, and
\nolinkurl{C-MIX}. Its opposite-bank records check the seventeen
displayed identities and their transfer to \(wp\).
The original E71 standalone opposite-bank claim retained six
exact solver verdicts without separately checked proof objects.
The shared argument here uses the displayed rational identities.
The finite-sector exclusions invoked earlier in this section
retain their exact solver premise.

\section{Joint removal at opposite ends}
\label{sec:joint}

Put the two private arms at \(a\) and \(c\), with outer bypasses
\(au\) and \(cp\). The arms at \(b\) and \(d\) are bare. We first try
Lemma~\ref{lem:packing} on each private arm with its outside fixed.
If neither can be replaced, we compare two changes on the same source.
The forward change lowers costs on the bare \(d\)-arm to repair the
private \(a\)-arm. The other change interchanges the roles of the two
ends. The joint step is needed only when both fixed-outside tests fail.

\subsection{Displaced rows and a fixed-outside repair}

Write a projected assignment as \(i\mid h\), where \(i=abcd\) and
\(h=uvwpqtx\) are bit strings. Both private bits have been minimized
in this description. Write \(s=(a,u,v)\) and \(k=(c,p,q)\) for the left
and right sites, using binary site numbers \(0,\ldots,7\).
Let \(A_s\) and \(A^R_k\) be the old minimized arm costs, including
their owned tables \(uv\) and \(pq\). The projected margin is
\[
 M(i\mid h)=A_s+A^R_k+
       \sum_{e\ \mathrm{outside\ both\ arms}}T_e((i,h)_e)-f_i .
\]
It is nonnegative because \(f_i\) is the original primitive minimum.
Let \(m_{i,s}\) be the least margin at row \(i\) and site \(s\), over
the 32 projected assignments with those pins. In
\eqref{eq:floor} we can equivalently write
\[
 e_s=\min\bigl(A_s,\min_{i:\,s\ \mathrm{consistent}}m_{i,s}\bigr),
 \qquad \ell_s=A_s-e_s,\qquad
 E_i=\{s:m_{i,s}=e_s,\ s\ \text{consistent with }i\}.
\]
Thus an old attaining site has \(m_{i,s}=0\). It is the \emph{sole}
old attaining site if all projected assignments of that row at other
sites have positive margins. Several assignments at the sole site
can tie.

For either end use that end's left-hand labeling. The odd-floor
argument of Section~\ref{sec:end} still applies when the far-end factor
\(U_{cd}(c,d,u,w)\) is minimized over the far-end private bit as well
as \(p,q,t,x\). Failure of the fixed-outside test therefore makes the even
bank \(\{0,3,5,6\}\) deficient. The selected preferred minimizers
already give \(\ell_s=A_s\) at \(0,5,6\). Section~\ref{sec:reduction}
also shows that every site in the deficient bank must be a sole
old attaining site of some row. Site \(3\) has bits \((a,u,v)=011\).
Preferred rows have a selected attainer at \(0,5\) or \(6\), so the
only rows that can have sole old site \(3\) are the four unpreferred
rows with \(a=0\), namely \(1,2,4,7\). Call such a row \emph{displaced}
because raising \(A_3\) would remove its old attainment.
In particular \(\ell_3=A_3\).

The first way to rescue a displaced row keeps the outside fixed.
It asks that \(m_{i,1}\) be at most \(A_1\), at most
\(m_{j,1}\) in every other compatible row \(j\), and at most both
\[
 K_0=A_1+A_2+A_4-A_0,\qquad K_5=A_1+A_4+A_7-A_5 .
\]
These comparisons imply \(m_{i,1}=e_1\), so site \(1=(001)\)
is a floor contact for that row. If all displaced rows pass, clamp
site \(1\) and choose old attaining sites off \(3\) for the other
rows. The even bank is missing site \(3\), so its deficient sum is
no longer a cut obstruction. At corners \(0,5\), any activated
neighbor cut with site \(1\) uses respectively \(e_1\le K_0,K_5\).
Here an activated cut is one whose required neighbors are all
clamped. At corner \(3\) the test follows from the strict floor
deficit and the old majority inequality at its antipode \(4\):
\[
 \ell_4\le A_4\le A_0+A_5+A_6=\ell_0+\ell_5+\ell_6
 \quad\Longrightarrow\quad
 \ell_1+\ell_2+\ell_7>\ell_3 .
\]
All other activated neighbor cuts use old attaining neighbors and
follow from the old majority inequalities. This proves the
fixed-outside repair, including when displaced rows share site \(1\).

\subsection{The finite reduction to two withdrawals}

Each candidate with a displaced row chooses an attaining projected
assignment at site \(3\). The hypotheses are its zero margin and
strictly positive margins at \emph{every} other site in the same
row. These hypotheses leave ties at site \(3\) free. There are
\(4\cdot32\) choices per preferred pattern and cross because
\(i\) fixes four observed bits and site \(3\) additionally fixes
\(u=v=1\), leaving five hidden bits.

In the coincident sector there are two preferred patterns and
three representative crosses up to reversal. The E73 certificate
files \nolinkurl{evidence/COINCIDENT-*.jsonl} and
\nolinkurl{evidence/COINCONTACT-*.jsonl} exclude 760 of these
\(3\cdot2\cdot128=768\) cases and prove all site-\(1\) comparisons
in the remaining eight. Thus this local argument alone suffices in
the coincident two-outer-arm case. It is consistent with the
coincident reductions already supplied by E51.

For different repeated groups assume both tests fail. The
single-direction certificates impose the strict even deficit
on both old profiles. With four crosses and one preferred pattern,
the files \nolinkurl{evidence/sole-physical/} exclude 485 of the
\(4\cdot128=512\) cases. All 27 remaining cases have row \(4\)
or \(7\). This explains why these are the only rows that can be
displaced in the tested orientation. The
\nolinkurl{evidence/CONTACT-*.jsonl} comparisons prove the
site-\(1\) repair for 16 of the 27 cases. The other 11 appear below. Every entry lists
\(h=uvwpqtx\), with the row indicated and site \(3\) throughout.

\begin{center}
\begin{tabular}{lll}
\toprule
Cross & Row \(4=0100\) & Row \(7=0111\)\\
\midrule
\(up\) & \(1100010\) & \(1101000,\ 1101001,\ 1111001\)\\
\(wp\) & & \(1101001\)\\
\(ut\) & \(1100010,\ 1100011,\ 1101110,\ 1110011\) & \(1101000\)\\
\(wt\) & \(1100011\) & \\
\bottomrule
\end{tabular}
\end{center}

To test the right end on the same source, exchange the two ends
and then complement the new \(b,d,x\). In coordinate order
\((a,b,c,d,u,v,w,p,q,t,x)\), the image under \(\rho\) is
\[
 (c,1-d,a,1-b,\ p,q,t,\ u,v,w,\ 1-x).
\]
The private bits \(r,s\) exchange places.
It restores the different-group convention, is its own inverse,
sends local row \(7\) to original row \(8\), and leaves row \(4\)
fixed. It sends \(wp\) to \(ut\) and fixes \(up,wt\).
Both fixed-outside failures imply a listed candidate on each end.
There are \(4\cdot4+1\cdot5+1\cdot1=22\) ordered pairs of
candidates in the representatives \(up,wp,wt\). Each paired
system adds the two sole-site conditions to the same margins
and observed values.

The paired-contact certificates exclude thirteen
pairs. Define \(h_0=1101000,\ h_1=1101001,\ h_2=1111001\).
For \(up\) the survivors are the eight pairs in
\(\{h_0,h_1,h_2\}^2\) other than \((h_2,h_2)\). For \(wp\) only
\((h_1,h_0)\) remains, with the right entry expressed in its
own \(ut\) gauge. No pair remains for \(wt\).
The nine surviving cases have local row \(7\) sole at site \(3\)
at both ends. This statement does not exclude a second displaced
row \(4\) on either end.

\subsection{Affordability on one of the two ends}

In a surviving forward case decrease \(P(1,1,0)\) and \(P(1,1,1)\)
by the same amount, where \(P(d,q,t)=T_{dq}(d,q)+T_{dt}(d,t)\).
The affected projected assignments are exactly those with \(d=q=1\).
The reversed change acts at \(b=0,v=1\) for both \(w\), by \(\rho\).
In each orientation let \(J\) consist of the sixteen affected
assignments at row \(7\), site \(0=(000)\). Indeed the remaining free
hidden bits are \(w,p,t,x\) in the forward orientation.
Set \(\delta=\min_{\omega\in J}M(\omega)>0\), because that row was
sole at site \(3\). Call the change affordable when \(\delta\) is
at most the two changed profile entries and every margin on the
affected line. The new margins are \(M'=M-\delta\) on the line
and \(M'=M\) elsewhere. No old zero margin lies on an affordable
line since \(\delta>0\). Row \(7\) gains a zero margin at site \(0\),
and all rows keep their old minimum. The changed slice of \(P\)
remains additive. For any nonnegative additive slice \(U(q,t)\),
take \(\min_t U(q,t)\) as its first factor and
\(U(q_0,t)-\min_t U(q_0,t)\) as its second, for a fixed \(q_0\).
Both are nonnegative and together give \(U\) on the same scopes.

In each of the five forward branches listed below the
\nolinkurl{evidence/LINE-*.jsonl} files verify both profile
capacities and all margin comparisons except the set in the last
column. The comparisons are \(\delta\le M(\eta)\) for the
displayed \(\eta\). Use the same table in the reverse gauge for
the other direction. The three possible comparison assignments
are written with their actual bits.
\[
 \begin{array}{c|c|c}
 \text{Label} & abcd\mid uvwpqtx & \text{Left site }(a,u,v)\\
 \hline
 \eta_0 & 0001\mid0001100 & 000\\
 \eta_1 & 0001\mid0101100 & 001\\
 \eta_2 & 1101\mid0101100 & 101
 \end{array}
\]
\[
 \begin{array}{c|l}
 \text{Cross and selected }h\text{ at row }7 & \text{Remaining }\eta\\
 \hline
 up,\ h_0\text{ or }h_1 & \eta_0,\eta_2\\
 up,\ h_2 & \eta_0,\eta_1,\eta_2\\
 wp,\ h_1 & \eta_0,\eta_2\\
 ut,\ h_0 & \eta_0,\eta_2
 \end{array}
\]
Here, for example, \(\eta_2\) has \(d=q=1\) and site \(5\)
even though its observed row is unpreferred. The comparable
margins on the other end are \(M(\rho\eta)\).

If both directions fail, select one failed comparison from each
list. In the forward direction failure at \(\eta\) means
\(M(\omega)>M(\eta)\) for \emph{every} \(\omega\in J\). In the
reverse direction the corresponding sixteen inequalities use
\(\rho J\) and \(\rho\eta\) in the same margins \(M\).
For the eight \(up\) pairs the list sizes are \(2,2,3\) on either
end, with the pair of sizes \(3,3\) omitted. This gives
\((2+2+3)^2-3^2=40\) conjunctions. The remaining \(wp\) pair
contributes \(2\cdot2=4\). The four comparison products in this
last case use the \(wp\) and \(ut\) rows of the table.
The \nolinkurl{evidence/PAIRED-LINE-R2-*.jsonl} files refute
all 44 conjunctions by exact rational contradictions. This
finite exclusion is the step that guarantees an affordable
direction.

\paragraph{One certificate written out.}
For an example of the finite exclusion, use cross \(up\) and
the candidate \((h_0,h_0)\), with the forward failure at
\(\eta_2\) and the reverse failure at \(\eta_0\).
Scale the finitely many strict primitive inequalities so that
their slack is at least one. Let \(g\) be the common upper
bound on the preferred values used in the certificate.
Let \(U_{s,r}\) be the physical energy of the five left arm
tables at site \(s\) with private bit \(r\), minus \(A_s\).
Then \(U_{s,r}\ge0\), and it is zero if \(r\) minimizes at
that site. Use \(M(i,h)\) in this display with \(i\) decimal
and \(h\) the seven hidden bits. The clause for minimizing
choices \(r=0\) at sites \(3\) and \(6\) uses
\begin{align*}
 & U_{2,0}+U_{7,0}-U_{3,0}-U_{6,0}\\
 &\quad -M(9,1000001)+M(1,1000001)-M(6,0010101)\\
 &\quad -M(12,0100010)+M(12,0101100)+M(13,1100001)\\
 &\quad +(g-f_6)+(f_7-g-1)+(f_8-g-1)+(g-f_9)\\
 &\quad +\bigl[M(7,0010101)-M(13,0101100)-1\bigr]\\
 &\quad +\bigl[M(8,0100010)-M(1,1100001)-1\bigr] = -4 .
\end{align*}
Each signed term is nonnegative under these hypotheses. The
subtracted plain margins are selected preferred zero margins.
The last two brackets use respectively an assignment in \(J\)
and one in \(\rho J\), compared to \(\eta_2\) and
\(\rho\eta_0\). Substituting the arm and margin formulas
cancels every cell, old profile entry and response coordinate.
Dividing by four gives the frozen certificate's sum \(-1\).
This is the second clause for that pair and failed-comparison
choice in \nolinkurl{evidence/PAIRED-LINE-R2-up.jsonl}.

Each sole, contact or paired system retains nonnegative cells and
profiles, all 2,048 projected margins, the selected preferred
equalities, strict parity separation, and the applicable majority
inequalities and old-arm deficits. The other arm can be relaxed to
a nonnegative eight-entry profile with those necessary properties.
On the tested arm each site must be the minimum of its two
private-bit costs. A contradiction may use the reverse arm
inequality only at a specified minimizing choice. The checker covers
all \(2^8\) choices of one minimizing bit per site by the union of
such clauses, including ties. The example clause covers the
choices with the two specified zero bits. For equalities bounding
a minimum directly the checker can instead use a convex average
of its candidate costs and a nonnegative combination of
inequalities. It reconstructs the required systems and checks
these rational identities without using the original search
solvers.

\subsection{Pack the first arm and remove the second}

Work in the affordable orientation. Row \(7\) now attains off
site \(3\). In this orientation the finite reduction above
leaves only row \(4\) as another possible displaced row.
Write \(H=\sum_{s\ \mathrm{odd}}A_s-\sum_{s\ \mathrm{even}}A_s>0\).
Here the sums use Hamming parity of the site bits.
If row \(4\) has an attainer off \(3\), set
\(B_3=A_3+H\) and leave the other entries unchanged. The two
bank sums of \(B\) are equal. The neighbor test at \(3\)
reduces to the old test at its antipode \(4\), and every
other neighbor sum stays at least its old value.
All rows still attain off \(3\), so this gives an exact
replacement.

If row \(4\) was displaced, its site-\(1\) assignments are
off the changed line because \(d=0\). With \(M'\) the margins
after withdrawal, set
\[
 e=\min\bigl(A_1,\min_{\omega:\,s(\omega)=1}M'(\omega)\bigr),
 \qquad B_1=A_1-e,\qquad B_3=A_3+H-e .
\]
Keep \(B_s=A_s\) at the other six sites. The remaining
certificate families show that \(e\) is the minimum of
\(M\) at row \(4\), site \(1\), and that \(e\le H,K_0,K_5\).
Their case index contains the eight surviving \(up\) pairs
and the \(wp\) pair in both orientations, giving ten forward
pairs when the affordable direction has been chosen. Each
pair adds one of the 32 possible attainers at row \(4\),
site \(3\). The \nolinkurl{evidence/mix-*/} files
exclude 290 of these 320 choices and provide stationary
comparisons for the 30 that remain.

A stationary comparison is to an unchanged margin or to a
fixed capacity. There are 224 site-\(1\) assignments in
other rows, of which 64 lie on the affected line. The 160
stationary assignments and the four bounds \(A_1,H,K_0,K_5\)
give 164 comparisons. The 64 affected site-\(1\) assignments
and the 64 affected site-\(3\) assignments, the latter with
the extra surplus \(H\), give the 128 moving comparisons
in \nolinkurl{evidence/MOVING-R2-*.jsonl}. A moving comparison
has form
\[
 \min_{i\mid h\ \mathrm{at\ row}\ 4,\ \mathrm{site}\ 1} M(i\mid h)
       \ \le\ G-\min_{\omega\in J}M(\omega),
\]
where \(G\) is the specified old margin or that margin plus
\(H\). Its strict negation says that every one of the 32
row-\(4\) margins plus every one of the 16 repair margins
exceeds \(G\). This form includes all ties. The site-\(3\)
surplus check also follows once affordability gives \(M'\ge0\)
and \(e\le H\).

Now no assignment under \(B\) can fall below its old row
minimum. At \(1\) this follows from the definition of \(e\),
and at \(3\) from \(B_3\ge A_3\). Row \(4\) attains at
\(1\), and row \(7\) attains at \(0\). Every other row
has an old attainer off \(3\). An old attainer at \(1\)
has unchanged zero margin after the affordable withdrawal,
so it forces \(e=0\) and survives as well. The bank sums
are equal because both have decreased by \(e\) from the
balanced profile with \(A_3\) raised by \(H\).
At \(0,5\) the neighbor tests follow from \(e\le K_0,K_5\).
At \(3\) the two occurrences of \(e\) cancel and the test
again reduces to the old test at \(4\). All other tests
follow from the old inequalities and \(B_3\ge A_3\),
since only corners \(0,3,5\) have site \(1\) as a neighbor.
Apply the circulation argument of Lemma~\ref{lem:packing}
with lower and upper degrees both prescribed by \(B\).
It gives nonnegative pair cells and preserves rationality.
This completes the first removal in either case.

\paragraph{Finish the proof of Theorem~\ref{thm:shortest}.}
The first replacement attaches at the original pole pair, so
the intermediate network still has width at most two and the
same corridor with one private arm. It has the same primitive
and absolute response vectors and hence the same strict gap.
The named premises apply to the whole stated class, including
this intermediate network. Apply the one-arm result (Lemma~\ref{lem:onearm}) in its own gauge on the actual
intermediate graph, reselecting preferred minimizers there.
E72 applies when the cross meets the remaining bypass root
and E71 applies when it meets the other root. Undo the
relabeling. Four bare arms give at most seven pair scopes
at each end, and the middle contributes five, for at most
\(7+7+5=19\) genuine pair scopes. The second replacement
retains rational nonnegative cells, treewidth at most two,
and the original separate \(C\), with all sixteen values
preserved.

\paragraph{Worked instance (SC-EX).}
Table~\ref{tab:e73-example} lists the two networks of the
\(23\)-to-\(19\) example. The common constant is \(C=-7/3\).
In units of \(1/16\) the left and right floor vectors are
\[
 (0,157,214,267,54,0,163,215),\qquad
 (1,160,360,345,158,1,343,325).
\]
On the left, rows \(0,7,12,8\), and on the right, rows
\(0,8,6,3\), force even floor sites \(0,3,5,6\), respectively.
The left even and odd totals in those units are \(430,640\),
and the right totals are \(690,1003\). The differences
\(105/8\) and \(313/16\) rule out both fixed-outside tests.

To repair the left arm, decrease the \(d=q=1\) line. Its
two capacities are \(183/8\) and \(385/16\). In units
of \(1/16\), the sixteen row-\(7\), site-\(0\) margins in
lexicographic \(wptx\) order are
\[
 (262,261,443,662,223,294,442,733,
   336,43,517,444,446,225,665,664).
\]
Their minimum \(43/16\) is also the smallest old margin
on the affected line. Row \(7\) gains attainment at the
projected assignment \(0111\mid0010101\). The first repair
uses \(H=213/16\). Row 4 has sole old attaining site 3. Its clipped
floor already permits contact at site 1, and the site-1 margin after withdrawal gives \(e=3/16\). Thus \(B_1=157/16\) and \(B_3=477/16\). The alternate direction
admits a withdrawal of \(1/8\). After the forward repair, only original row 8 is displaced.
Reflecting the ends sends it to row 7 with cross \(ut\). To use
Table~\ref{tab:onearm-repair}, normalize the bare end as in
Section~\ref{sec:end}. The new boundary labels are
\((a',b',c',d')=(c,1-d,b,1-a)\). The corresponding hidden coordinates are
\[
 (u',v',w',p',q',t',x')=(p,q,t,\ w,v,u,\ 1-x).
\]
The cross is now \(up\), and the displaced row is 4 with sole
projected attainer 610. Since \(M(936)=6/16<m_{4,1}=112/16\),
\(Q\) fails. The \(c\) repair withdraws \(\delta_c=1/8\) on
\(c'=0,q'=1\), the original line \(b=0,v=1\). The constructor
packs the clamped floors on \(cpq\), giving
\((1,160,360,658,158,1,343,325)/16\) in the printed target.
Raising only the old \(A_3\) by \(H=364/16\) as in the existence
proof instead gives \((1,166,363,709,200,1,343,325)/16\).
Both profiles give the same sixteen absolute costs with the same outside
tables and the original constant.
The common primitive vector in units of \(1/16\) is
\[
 (817,833,833,817,974,780,815,937,870,782,817,833,817,834,833,817).
\]
Its even-parity gap is \(1\). The reproducibility package's
\nolinkurl{support/corridor/worked-example.json} carries
both literal networks for direct assignment evaluation.

\section{A four-layout obstruction on a longer corridor}
\label{sec:obstruction}

Let
\[
 E_0=\{au,av,bv,bw,cp,cq,dq,dt,uv,uw,vw,pq,pt,qt,\ ux,wx,px,tx\},
\]
where \(ij\) denotes the scope \(\{i,j\}\). The four target layouts
have vertex order \(a,b,c,d,u,v,w,p,q,t,x\) and scope sets
\(E_0\cup\{up\}\), \(E_0\cup\{ut\}\), \(E_0\cup\{wp\}\), or
\(E_0\cup\{wt\}\). The obstruction concerns these four labelled graphs with the displayed
boundary attachments.
The archived source E87 has graph \(E_0\cup\{wz,pz,xz\}\) with an extra
hidden bit \(z\). Its middle bags are \(uwx,wxz,xzp,xpt\).
It has treewidth two and twenty-one genuine pair scopes.
Its constant is \(C=-7/3\), and the primitive response in lexicographic
order is
\begin{equation}
 \frac1{6062}(206,262,306,224,304,260,260,276,
               262,174,260,274,206,262,306,224).
 \label{eq:e92response}
\end{equation}
The primitive cells are given in Appendix~\ref{app:source}. Its smallest
odd value and largest even value differ by \(1/3031\).

\begin{theorem}[Four-layout obstruction, SC-02]
\label{thm:e92}
The sixteen absolute costs in \eqref{eq:e92response} plus \(C=-7/3\)
cannot be realized on any of the four prescribed target layouts at
that same separate \(C\) and with zero added baseline. Every target
table is free to take arbitrary finite nonnegative real cells,
including additive or zero tables. Tied minimizers are allowed.
\end{theorem}

\begin{proof}
We describe the elimination for a fixed cross \(s\tau\), with
\(s\in\{u,w\}\) and \(\tau\in\{p,t\}\). Write \(j=ab\), \(k=cd\).
At each fixed \(j,u,w\), form the left primitive end cost by adding
\(T_{au},T_{bw},T_{uw}\) to the minimum over \(v\) of
\(T_{av}+T_{bv}+T_{uv}+T_{vw}\). Each table is evaluated at the displayed
bits for its endpoints. On the right, at fixed \(k,p,t\) use
\(T_{cp}+T_{dt}+T_{pt}\) plus the minimum over \(q\) of
\(T_{cq}+T_{dq}+T_{pq}+T_{qt}\). This gives \(16\) two-way minima at
each end. Add \(T_{ux}+T_{wx}\) on the left and \(T_{px}+T_{tx}\) on
the right. At each fixed \(j,x,s\) or \(k,x,\tau\), minimize the other root
of that end. This produces \(16\) two-way minima per end. Call the
resulting profiles \(L_j(x,s)\) and \(R_k(x,\tau)\). The last gates are
\[
 B_j(x,\tau)=\min_s\{L_j(x,s)+T_{s\tau}(s,\tau)\},\qquad
 D_{jk}(x)=\min_\tau\{B_j(x,\tau)+R_k(x,\tau)\},\qquad
 f_{jk}=\min_x D_{jk}(x).
\]
These groups have \(16,32,16\) gates, respectively. Thus there are
\(128\) gates in all. Every value is a minimum of nonnegative sums, so
the condition \(m\ge0\) below removes no physical target.

For each of the \(76\) cells enforce nonnegativity. A gate
\(m=\min(A,B)\) is enforced by \(m\ge0,\ m\le A,\ m\le B\) and
\((A\le m)\lor(B\le m)\). The sixteen output equalities impose
\eqref{eq:e92response}. The convention of fixed \(C\) excludes adding
a separate offset to the primitive sums. The elimination identifies
the resulting absolute costs with the desired values when that same
\(C\) is added once. Conversely, an exact target at that \(C\) gives
the actual gate minima and hence a solution of this system.

The systems have \(620\) clauses each, counting the \(76\) nonnegativity
constraints and two inequalities per final equality. Each additional
arithmetic clause is justified by a rational combination of the
negated clause's linear tests. The combination cancels every variable
and gives a strictly impossible constant inequality, with strictness
tracked when the constant bound is zero. The Boolean refutations then
add clauses by reverse unit propagation: assuming the negations of
the clause being added forces a conflict by unit propagation.
Each proof reaches the empty clause.
\begin{center}
\begin{tabular}{lrr}
\toprule
Layout & Exact rational implications & Reverse unit propagation additions\\
\midrule
\(up\) & \(5{,}409\) & \(4{,}319\)\\
\(ut\) & \(5{,}388\) & \(4{,}274\)\\
\(wp\) & \(5{,}776\) & \(4{,}141\)\\
\(wt\) & \(5{,}718\) & \(4{,}763\)\\
\midrule
Total & \(22{,}291\) & \(17{,}497\)\\
\bottomrule
\end{tabular}
\end{center}
The certificate replays reconstruct the target formulas and check
all arithmetic cancellations and propagation steps. These four
refutations use target variables only. The theorem follows from
the equivalence with the physical systems.
\end{proof}

\section{Scope, further extensions, and assurance}

\subsection{Scope and further directions}
Theorem~\ref{thm:shortest} starts with the normalized shortest input.
A general width-two source needs a separate reduction. The bound is
an upper bound, including when an output table is additive.
Theorem~\ref{thm:e92} excludes the four listed graphs for one longer
corridor response with fixed \(C\). The realizability question for
other graphs, the effect of allowing a free primitive-cost offset
for this obstruction, and the general nineteen-scope problem remain open.

\subsection{Research standard, status and verification}
The governing standard is the author's own published research and
verification protocol, the \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version 2.6, editorial edition 2
\cite{aimr}. Both principal claims are provisional. 
Table~\ref{tab:premise-map} records which inputs give the mathematical implication and
what has been checked. An exact solver verdict and a proof checked
one inference at a time provide different kinds of evidence.

\begingroup\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.19\textwidth} >{\raggedright\arraybackslash}p{.37\textwidth} >{\raggedright\arraybackslash}p{.37\textwidth}@{}}
\caption{Premises and evidence for the two principal claims.}\label{tab:premise-map}\\
\toprule
Item & Role and source & Evidence and examination\\
\midrule
\endfirsthead
\toprule
Item & Role and source & Evidence and examination\\
\midrule
\endhead
Assumption~\ref{ass:claw} and its PS-01 derivation &
Synchronized end-claws for arbitrary selections at fixed interfaces.
Proposition~2.1(1)--(4) in \cite{parity} identifies the four ternary inputs
from \cite{ternary} and the fixed-triangle argument. &
The theorem assumes the synchronized minimizers. PS-01 derives them conditional on the four inputs. The Revision 1 exposition reviews did not recheck the upstream ternary results.\\
E7 and E50 &
Disjoint two-end and middle-path geometry gives the structural starting
point. The theorem here assumes the displayed shortest class. &
The derived scope needs any separate reduction for a broader class.
The E51 review retained those imports within its own broader coverage.\\
E51 &
End-reduction and same-end exclusions in ten finite systems.
The scope-to-system argument is in Section~\ref{sec:end}. &
All ten frozen and regenerated systems ran under Z3 5.3.1 in the E51
review. That component reviewer separately rebuilt three. The E73 reviewer also rebuilt
and reran the two same-end systems under Z3 4.13.3.0.\\
E71, E72 and E73 &
One-arm branches, shared odd-floor identities, and two-arm removal and
handoff, at their named premises. &
Scoped AI component reviews and exact rational checks. The 17 identities
here cover the common odd-floor step in the composition.\\
E92 &
Four-layout free-table obstruction for source E87 at the original constant. &
Four checked rational and propositional refutations. Exact replays and
separate receiving readers checked the arithmetic and proof steps.\\
\bottomrule
\end{longtable}
\endgroup

The first Revision 1 exposition report did not rerun Z3. The second reports
that it ran all ten bound E51 queries under Z3 5.3.1 and reproduced the
recorded results. The ten E51 UNSAT verdicts have no separately checked
proof objects. The channel and triangle-to-star routes are optional
alternatives to the zero-table convention in the main proof.
The 18-scope equality classification, additive-cross compression, and
other graph reductions from the supporting studies are outside the
principal upper theorem's dependency chain.

\subsection{AI assistance and actual human assessment}
Robert Barritz directed the work. OpenAI Codex and GPT assisted with the
proofs, software and writing. Claude Opus 5.5 supplied the four obstruction
proofs and, in separate sessions, reviewed both arguments in private Revision 5
and the exposition of Version 1. GPT-6 Astra Pro reviewed both claims in the
first Version 1 printing. Both reviewers share model families with contributors.
No human mathematical examination is recorded. The support report gives the
full credits.

\subsection{Tools and computational resources}
The rational and Boolean verifiers use exact arithmetic and discrete
propagation. The E51 systems use exact linear-real-arithmetic solver
queries. The local package was checked under Python 3.14.6.
The corridor replay compares the regenerated reports byte for byte
with the archived reports. The rational proofs of the corridor cases
and the E92 refutations replay from fixed certificates. The optional E51 verification
reruns the ten bound SMT queries.

\subsection{Reproducibility and supporting material}
The accompanying support archive is \suppfile. Its README gives quick
and full replay commands. The Verification and Reproducibility Report
is at \reportpath. The exact proof notes below are accessible directly
in \texttt{support/corridor/notes/}. Section~\ref{sec:joint}'s
\texttt{evidence/} paths are relative to \texttt{support/corridor/studies/e73/}. The corridor README gives the replay commands.

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.39\textwidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Passage & Human-readable support locator\\
\midrule
End states and shortest geometry &
Fixed-triangle claw lemma and \S2 of
\nolinkurl{studies/e51/premises/PS01_R2.md} (relative to
\texttt{support/corridor/}).
\texttt{E51.md} \S\S1--2, with \texttt{E7-geometry.md} and
\texttt{E50-geometry.md} for the larger-source hypotheses.\\
Arm floors and end simplification &
\texttt{E51.md} \S\S3--5 and \texttt{E51\_PROOF\_CLARIFICATIONS.md}
in \texttt{support/corridor/}.\\
One-arm handoff and odd-floor identities &
\texttt{E71.md}, clipped-floor branches, and \texttt{E72.md},
common rational proof and physical construction.\\
Two-arm choice and worked literal &
\texttt{E73.md} \S\S2--8 and \texttt{worked-example.json}
in \texttt{support/corridor/}.\\
Four-layout exact refutations &
\texttt{support/e92/README.md}, literal, formula encoder and
per-layout proof files listed there.\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Reuse and declarations}
The author's intended reuse terms for original material are CC0 1.0
Universal \cite{cc0}. Cited or imported material retains its applicable rights.
The support gives the provenance and reuse terms for its contents.

\subsection{Corrections}
Corrections can be reported at \url{https://tally.so/r/XxVr7O}.
Please identify the revision and theorem, equation, or artifact involved.

\appendix
\Needspace{7\baselineskip}
\section{Literal source for the four-layout obstruction}
\label{app:source}
Each row gives the cells in endpoint order \(00,01,10,11\), in units
of \(1/6062\). The endpoint order is the order printed in the first
column. The separate constant is \(C=-7/3\). Fixing one of the
sixteen boundary rows leaves eight binary hidden variables, so full
assignment evaluation checks the primitive vector in
\eqref{eq:e92response} from \(4{,}096\) energies.

\begin{center}
\begin{tabular}{lrlr}
\toprule
Scope & Scaled cells & Scope & Scaled cells\\
\midrule
$au$ & $(0,263,0,0)$ & $vw$ & $(34,0,0,110)$\\
$av$ & $(0,100,90,0)$ & $wx$ & $(0,0,0,2)$\\
$bv$ & $(0,126,30,0)$ & $wz$ & $(0,44,3139,0)$\\
$bw$ & $(0,78,68,0)$ & $pq$ & $(50,0,0,48)$\\
$cp$ & $(0,136,10,0)$ & $pt$ & $(88,0,0,14)$\\
$cq$ & $(0,56,90,0)$ & $px$ & $(0,0,0,2)$\\
$dq$ & $(0,142,0,0)$ & $pz$ & $(0,0,148,0)$\\
$dt$ & $(0,90,58,0)$ & $qt$ & $(0,0,0,341)$\\
$uv$ & $(34,0,0,181)$ & $tx$ & $(0,0,146,0)$\\
$uw$ & $(0,0,0,92)$ & $xz$ & $(0,106,0,0)$\\
$ux$ & $(0,144,2,0)$ &  & \\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Source for the paired-withdrawal example}
\label{app:worked-source}

The vertex order is \(abcduvwpqtxrs\), with private arms at \(a,c\).
The constant is \(C=-7/3\). Cells appear in units of \(1/16\) in
the order \(00,01,10,11\) for the two endpoints printed. There are
\(23\) genuine pairs. The two literal networks are also given in
\texttt{support/corridor/worked-example.json}.

\begin{table}[!ht]
\centering
\small
\begin{tabular}{rll}
\toprule
Scope & Source cells & Target cells\\
\midrule
\(au\) & \((0,0,0,108)\) & \((0,110,0,5)\)\\
\(av\) & -- & \((0,157,54,0)\)\\
\(ar\) & \((0,160,54,0)\) & --\\
\(bv\) & \((0,216,0,0)\) & \((0,214,161,161)\)\\
\(bw\) & \((0,418,161,361)\) & \((0,418,0,200)\)\\
\(cp\) & \((0,0,0,145)\) & \((1,186,1,12)\)\\
\(cq\) & -- & \((0,159,157,0)\)\\
\(cs\) & \((0,165,200,0)\) & --\\
\(dq\) & \((0,0,0,366)\) & \((0,0,0,323)\)\\
\(dt\) & \((201,0,0,19)\) & \((201,0,0,19)\)\\
\(uv\) & \((0,0,0,107)\) & \((0,0,104,210)\)\\
\(uw\) & \((108,0,0,111)\) & \((108,0,0,111)\)\\
\(ux\) & \((0,110,0,0)\) & \((0,110,0,0)\)\\
\(ur\) & \((0,0,214,0)\) & --\\
\(vw\) & \((161,0,0,55)\) & \((161,0,0,55)\)\\
\(vr\) & \((0,55,161,0)\) & --\\
\(wp\) & \((291,0,142,0)\) & \((291,0,142,0)\)\\
\(wx\) & \((0,0,292,0)\) & \((0,0,292,0)\)\\
\(pq\) & \((1,0,0,180)\) & \((0,0,174,313)\)\\
\(pt\) & \((0,0,0,38)\) & \((0,0,0,38)\)\\
\(px\) & \((72,0,0,0)\) & \((72,0,0,0)\)\\
\(ps\) & \((0,1,364,0)\) & --\\
\(qt\) & \((166,184,0,201)\) & \((166,184,0,201)\)\\
\(qs\) & \((0,198,167,0)\) & --\\
\(tx\) & \((39,0,0,181)\) & \((39,0,0,181)\)\\
\bottomrule
\end{tabular}
\caption{Literal source and target for the opposite-end example.
Cells are in endpoint order \(00,01,10,11\) in units of \(1/16\).
A dash denotes an absent scope. Both networks have \(C=-7/3\).}
\label{tab:e73-example}
\end{table}

\end{document}